\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,enumitem,longtable,multirow,float,etoolbox,aliascnt}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing,patterns,matrix,backgrounds}
\usepackage{xurl}

\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{definition}

\newtheorem{research}{Question}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\newcounter{argumentindex}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}\stepcounter{argumentindex}\label{argument:\arabic{argumentindex}}}

\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\go}[1]{\hyperref[#1]{\ref*{#1}}}
\newcommand{\prooflink}[1]{\hyperref[#1]{proof}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cK}{\mathcal K}
\newcommand{\cH}{\mathcal H}

\newcommand{\dd}{\,d}
\newcommand{\sech}{\operatorname{sech}}
\hypersetup{pdftitle={When one linear measurement is minimax in a Gaussian inverse problem},pdfauthor={Eren Ercan}}
\title[One Gaussian measurement]{When one linear measurement is minimax in a Gaussian inverse problem}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
For a scalar linear functional on a Hilbert ball with Gaussian white noise, one linear measurement attains the unrestricted minimax squared risk if and only if either a two-point prior is least favourable or the image of the target vector under the observation operator $A$ lies in an eigenspace of $AA^*$ or vanishes. In the two-point case we give the measurement, the nonlinear rule and the risk. The largest uniform bound on the norm of the whitened observation operator guaranteeing this case is the scalar bounded-normal threshold approximately $1.056743514$. The sharp bound uses a two-variable interval calculation. For a convex set of possible means and targets we give a necessary and sufficient geometric test for two-point optimality. With one scalar reading the exceptional strengths near zero have finite logarithmic measure, and every set of finite outer logarithmic measure can occur as a subset of the exceptions. For compact semialgebraic designs the set of strengths giving two-point optimality has finitely many components.
\end{abstract}
\maketitle
\tableofcontents
\section*{Results}
\small
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.245\linewidth}>{\raggedright\arraybackslash}Xl@{}}
\toprule
Hypotheses & Conclusion & Statement and proof\\\midrule
Hilbert ball & Sharp uniform radius for a two-point prior & \go{th:ball}, \prooflink{pr:ball}\\[3pt]
Arbitrary strength & Classification of one linear measurement on a ball & \go{th:one}, \prooflink{pr:one}\\[3pt]
Convex experiment & Planar containment and bounds for the risk gap & \go{th:test}, \prooflink{pr:test}\\[3pt]
Closed subspace & Characterisation by least favourable priors & \go{th:fibre}, \prooflink{pr:fibre}\\[3pt]
One scalar reading & Sharp size of the exceptional set near zero & \go{th:line}, \prooflink{pr:line}\\[3pt]
Semialgebraic set & Finitely many transitions and a power law & \go{th:tame}, \prooflink{pr:tame}\\
\bottomrule\end{tabularx}\normalsize\par\medskip
\section{How many measurements does a functional need?}
Suppose that an unknown $u$ lies in the unit ball of a real separable Hilbert
space. We want $\pair{\ell}{u}$, where $\ell\ne0$, and observe
\[
   Y(h)=\eps\pair{Au}{h}+W(h),\qquad h\in\cH .
\]
Here $A$ is a bounded operator into a real separable Hilbert space, $\eps>0$
and $W$ is isonormal Gaussian noise, with covariance $\pair{h}{k}$ at
$h,k$. A measurement is one $Y(e)$, with $\norm e=1$. We allow every
measurable function of the measurements we retain. Write $C$ for the
infimum over all rules of the worst expected squared error, and $P$ for
the largest Bayes risk over priors with at most two points.

The best affine rule uses one measurement. Its worst risk is
$\pair{\ell}{(I+\eps^2 A^*A)^{-1}\ell}$.
The modulus of continuity determines this risk on much more general
convex sets \cite{Donoho}. How often does one measurement retain the
entire improvement available to nonlinear rules?

For a standard normal $Z$ put
\[
 M(d)=e^{-d^2/2}\E\sech(dZ),\qquad
 M(c)=\E\tanh^2(cZ),\qquad
 1.0567435135<c<1.0567435138 .
\]
The crossing $c$ is unique since the left side decreases strictly from
one to zero and the right side increases strictly from zero to one.
It is the threshold for a symmetric two-point prior in the bounded
normal mean problem \cite{CS,DLM}.

\begin{maintheorem}\label{index:maintheorem-800001}\label{th:ball}
If $\eps\norm A\le c$, then
\[
 C=P=\max_{\norm u\le1}\pair{\ell}{u}^{\,2}M(\eps\norm{Au}).
\]
Choose a maximiser $u_*$ with $a=\pair{\ell}{u_*}>0$. If $Au_*\ne0$,
put $e=Au_*/\norm{Au_*}$ and $d=\eps\norm{Au_*}$. The minimax rule is
$a\tanh(dY(e))$. The conclusion still holds under the weaker condition
$\eps\norm{A^*e}\le c$. When $Au_*=0$ the rule is zero.
The uniform constant is sharp already in dimension one.
\end{maintheorem}

\begin{maintheorem}\label{index:maintheorem-800002}\label{th:one}
At every strength the minimax risk on a Hilbert ball is attainable
from at most one measurement if and only if
\[
 C=P\qquad\text{or}\qquad AA^*A\ell\in\operatorname{span}\{A\ell\}.
\]
If $A\ell\ne0$ and the second condition holds, one may always measure
in direction $A\ell$. If $A\ell=0$, no measurement is needed.
\end{maintheorem}

For example, with $A=\operatorname{diag}(1,\sqrt{20})$ and
$\ell=(1,1)/\sqrt2$, both coordinates are necessary as soon as
the two-point lower bound is strict. At strength one Sadahiro
\cite{Sadahiro} gives a certified six-point solution for this example.
The classification above also covers noncompact operators and
functionals with a component in the kernel of $A$.

\section{The two-point lower bound}
We now let the signal and target vary over a weakly compact convex set
$\cK\subset\cH\times\R$. At $(x,t)$ the mean of $Y(h)$ is
$\eps\pair{x}{h}$ and the target is $t$. Translate the target range to
$[-T,T]$ with $T>0$. Put
\[
 D=(\cK-\cK)/2,\qquad
 \omega(r)=\max\{a:(p,a)\in D,\ \norm p\le r\}.
\]
This is the half modulus. The affine minimax risk and the two-point
lower bound are respectively
\begin{equation}\label{eq:mod}
 Q=\max_{r\ge0}\frac{\omega(r)^2}{1+\eps^2r^2},\qquad
 P=\max_{r\ge0}\omega(r)^2 M(\eps r).
\end{equation}
For the first formula, a pair of half difference $(p,a)$ gives the lower
bound $a^2/(1+\eps^2\norm p^2)$ by minimising
$\norm v^2+(a-\eps\pair v p)^2$ over the linear coefficient $v$.
At a maximising pair with $a>0$ take $v=a\eps p/(1+\eps^2\norm p^2)$.
The first variation over $D$ says that $t-\eps\pair v x$ has its full
range between the pair endpoints. Centring that range proves equality.
For the second formula the Bayes risk on a pair is concave in the
mixing weight and symmetric under reflection, hence maximal at equal
weights. After centring, the posterior mean of the sign is $\tanh(dS)$,
where $S$ has mean $\pm d$ and variance one, and $d=\eps\norm p$.
Integration of its posterior variance gives $M(d)$.

\begin{lemma}\label{index:lemma-800001}\label{lm:scalar}
Put $\psi=-\tfrac12\log M$ and $H(d)=\E\sech^4(d(Z+d))$. Then
\[
 M(d)=\E\sech^2(d(Z+d)),\qquad
 \rho(d):=\psi'(d)=dH(d)/M(d),\qquad \psi''(d)>0 .
\]
The positive maximising half difference $(p,a)$ for $P$ is unique.
\end{lemma}
\begin{proof}
Even integrands have the same expectation under the positive endpoint
and the equal mixture. The mixture density relative to $Z$ is
$e^{-d^2/2}\cosh(dZ)$. Differentiating $M$ and integrating
$Z\sech(dZ)\tanh(dZ)$ by parts gives $M'=-2dH$. Under the
probability law tilted by $\sech(dZ)$,
\[
 2\psi''=1+\E_*Z^2\sech^2(dZ)-\Var_*(Z\tanh(dZ)).
\]
The tilt decreases in $|Z|$, so $\E_* Z^2\le1$. This proves positivity.
Now $\log a-\psi(\eps\norm p)$ is strictly concave on $a>0$ and
weakly upper semicontinuous. A positive maximum of the original risk
exists by compactness.
\end{proof}

Choose endpoints $(x_0,t_0)\pm(p,a)$ in $\cK$. If $p=0$, the first
variation gives $a=T$, so $C=P=T^2$. Otherwise write
\[
 e=p/\norm p,\quad d=\eps\norm p,\quad b=a\eps\rho(d),\qquad
 s=\eps\pair e{x-x_0},\qquad q=(t-t_0)/a .
\]
The first variation and the posterior mean on this pair give
\begin{equation}\label{eq:strip}
 |q-\rho(d)s|\le 1-d\rho(d),\qquad
 f(Y)=t_0+a\tanh\big(d(Y(e)-\eps\pair e{x_0})\big).
\end{equation}
The strip contains the entire projected experiment. The next result
describes precisely what the strip leaves undecided.

\begin{maintheorem}\label{index:maintheorem-800003}\label{th:test}
Set $R_d(s,q)=\E(\tanh(d(Z+s))-q)^2$ and
$V=\max_{\cK} a^2(R_d(s,q)-M(d))$. Then $C=P$ if and only if
the projection $(s,q)$ of $\cK$ lies in the planar region
\[
   (q-\mu(s))^2\le M(d)-\Var(\tanh(d(Z+s))),\qquad
   \mu(s)=\E\tanh(d(Z+s)).
\]
In that case $f$ is minimax. In general, if $D_x$ is the diameter of
the signal set and $L=4T^2\exp(\eps^2D_x^2+d^2/2)$, then
\[
  (\sqrt{L+V}-\sqrt L)^2\le C-P\le V.
\]
\end{maintheorem}
\begin{proof}\phantomsection\label{pr:test}
The risk of $f$ gives the upper bound. Mix mass $\theta$ at a worst
point into the binary prior. Write $g$ for the binary mixture density
and $k$ for the new point's density relative to the noise centred at
$x_0$. The risk of $f$ under the enlarged prior is $P+\theta V$.
The gain from updating its posterior mean is
\[
 \int\frac{\theta^2 k^2(t-f)^2}{(1-\theta)g+\theta k}
 \le \frac{\theta^2 L}{1-\theta},
\]
since $g\ge e^{-d^2/2}$ and $\int k^2\le\exp(\eps^2D_x^2)$.
Take $1-\theta=\sqrt{L/(L+V)}$. Expanding the square around $\mu(s)$
gives the displayed region.
\end{proof}

\begin{lemma}\label{index:lemma-800002}\label{lm:tangent}
At $(d,1)$ the partial derivatives $(R_s,R_q)$ equal $(-2dH,2M)$,
and $(R_{ss},R_{sq},R_{qq})=(2d^2 H,-2dM,2)$. Thus
\begin{align}
 R_d(d+h,1+\rho(d)h)-M(d)&=\beta(d)h^2+O(d^3|h|^3),\label{eq:tang}\\
 \beta(d)&=d^2H(d)\frac{H(d)-M(d)^2}{M(d)^2}>0\quad(d>0),\nonumber\\
 \beta(d)&\sim 2d^6\qquad(d\downarrow0).\nonumber
\end{align}
The remainder is uniform for bounded $d,h$.
\end{lemma}
\begin{proof}
Write $U=\tanh(dS)$ and $J=1-U^2$. The positive endpoint density
relative to the mixture is $1+U$, so $\E_+[(1-U)g(U)]=\E_{\rm mix}[Jg(U)]$.
Differentiation gives the stated entries, since $\E_{\rm mix} UJ^2=0$.
Each differentiation on the line costs a factor $O(d)$.
Also $H-M^2=\Var_+ J$, and $(J-1)/d^2\to-Z^2$ in $L^2$.
\end{proof}

Consequently a segment in the supporting face starting at either
contact and changing $s$ forces $C>P$. At the other extreme, suppose
the signed slack at an endpoint $(x_j,t_j)=(x_0,t_0)+j(p,a)$,
$j=\pm1$, satisfies
\[
 \gamma=j(t_j-t+b\pair e{x-x_j})\ge k\pair e{x-x_j}^2
 \qquad\text{when }j(t-t_0)\ge0
\]
with a common $k>0$ for all small $\eps$. Then $C=P$ there.
Indeed, $a\to T$, $d=O(\eps)$ and the signed tangent ordinate tends
uniformly to one. Lowering it by $\gamma/a$ to a nonnegative ordinate
reduces squared risk by at least $\gamma/(2a)$, since $\mu(s)=O(\eps^2)$.
The tangent excess is $O(\eps^6\pair e{x-x_j}^2)$ by \eqref{eq:tang}.
This argument also explains why a tangent alone cannot decide equality.

\section{The sharp radius on a Hilbert ball}
Absorb $\eps$ into $A$ in this section. The paired set is now
centrally symmetric, so $D=\cK$ and we may take the two parameters
$\pm u_*$. Write $\xi=\norm{A^*e}$, $B=1-d\rho(d)$.
If $d>c$ the origin violates Theorem~\ref{th:test}.
If $0<d\le c$ then $B>0$, since $d\rho(d)$ is increasing and
$1-c\rho(c)>1/10$ as verified below. Stationarity on the ball gives
\begin{equation}\label{eq:normal}
 \norm{u_*}=1,\qquad \ell/a=\rho(d)A^*e+B u_* .
\end{equation}
Indeed the gradient is an outward normal whose inner product with
$u_*$ equals $B$. It follows that the entire test concerns a single
ellipse,
\begin{equation}\label{eq:ellipse}
  s=d v+\sqrt{\xi^2-d^2}\,w,\qquad q=\rho(d)s+Bv,\qquad v^2+w^2\le1 .
\end{equation}
Here $v=\pair{u_*}u$ and the other coordinate is perpendicular to $u_*$.
When $\xi=d$ the image is a segment. In either case testing the circle
suffices by convexity in $q$ at fixed $s$. At fixed $d$ the ellipses
are nested as $\xi$ increases.

\begin{proof}[Proof of Theorem~\ref{th:ball}]\phantomsection\label{pr:ball}
It suffices to treat $\xi=c$. Parameterise the circle by
$C_z=(1-z^2)/(1+z^2)$ and $S_z=2z/(1+z^2)$. Put
\[
 d=c C_u,\qquad s=c C_v,\qquad
 q=\rho(d)s+B(C_uC_v+S_uS_v),\qquad F(u,v)=M(d)-R_d(s,q).
\]
Choosing the first axis in the direction of $A^*e$ gives these
coordinates. Central reflection reduces the test to
$0\le u\le1$, $-1\le v\le1$. The closed interval verification below
proves $F\ge0$ on this rectangle. Theorem~\ref{th:test} now applies.
For a scalar ball observed with norm greater than $c$, an endpoint
maximiser has $d>c$, while an interior maximiser has $d\rho(d)=1$
and hence also $d>c$. The origin gives strict failure in both cases.
\end{proof}

\begin{figure}[!t]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[shift={(2.45,2.25)},scale=1.83]
\fill[PaleBlue] (0,0) circle (1);
\draw[Blue,thick] (0,0) circle (1);
\draw[Ink,->] (-1.15,0)--(1.28,0) node[right] {$s/c$};
\draw[Ink,->] (0,-1.12)--(0,1.2);
\draw[Teal,very thick,->] (0,0)--(.8,.6) node[right] {$u_*$};
\draw[Rust,very thick,->] (0,0)--(.28,.96) node[above] {$u(v)$};
\draw[Teal,dashed] (.8,.6)--(.8,0) node[below] {$d/c$};
\draw[Rust,dashed] (.28,.96)--(.28,0);
\end{scope}
\begin{scope}[shift={(9.5,2.27)},xscale=2,yscale=1.82]
\fill[PaleBlue] (-1,0) rectangle (1,1);
\draw[Blue,thick] (-1,0) rectangle (1,1);
\draw[Ink,->] (-1.15,0)--(1.27,0) node[right] {$v$};
\draw[Ink,->] (0,-.14)--(0,1.23) node[above] {$u$};
\draw[Teal,very thick] (0,0)--(1,1) node[right] {$v=u$};
\draw[Teal,dashed,thick] plot[domain=.67:1,samples=22] ({-1/\x},\x);
\fill[Teal] (-1,1) circle (1.45pt);
\draw[Teal,<-] (-1.16,.86)--(-1.39,.54) node[below] {$v=-1/u$};
\foreach \x in {-1,1}{\fill[Rust] (\x,0) circle (1.65pt); \node[below=3pt] at (\x,0) {$\x$};}
\node[Rust] at (0,-.62) {The centre ties at both red points.};
\end{scope}
\end{tikzpicture}
\caption{The two directions on the unit circle determine the contact and the location being tested. Near the green loci the risk difference vanishes to second order in $v$. Near either red point one needs both variables.}
\label{fig:circle}
\end{figure}

\subsection*{Verification on the closed rectangle}
There are zeros on the diagonal and at the corners. At $v=u$ and
$v=-1/u$ the value and $v$ derivative vanish identically by
Lemma~\ref{lm:tangent}. The second identity holds also outside the
rectangle. At $(0,\pm1)$ we have $F=0$ by the defining equation for
$c$ and $\nabla F=0$ since $C'_0=0$ and $R_s=R_q=0$ at $(s,q)=(0,0)$.
These identities remove the need to round a zero away from zero.

The accompanying source \texttt{ellipsoid\_check.cpp} performs the
following finite calculation. It starts with the two unit squares and
quarters a box by bisecting each interval whenever
no test succeeds. For a box $U\times V$ the four sufficient tests are
\begin{enumerate}[itemsep=2pt]
\item Bound $F_{vv}$ below by a positive number on the box enlarged
in the $v$ variable to include $v=u$ or $v=-1/u$ for every
$u\in U$. Integrate twice from the corresponding zero.
\item Include a red corner in the box and prove positive definiteness
of the Hessian throughout the enlarged box by the two leading minors.
\item Evaluate $F$ on the box and obtain a nonnegative lower bound.
\item With midpoint $m$, interval displacement $h$ and Hessian enclosure
$J$ on the box, bound $F(m)+\nabla F(m)\cdot h+h^\top J h/2$ below by zero.
\end{enumerate}
The full interval for $c$ given in Section 1 is used at every step.
At the two endpoints, $M(d)-\E\tanh^2(dZ)$ lies respectively in
$[1.50,1.55]\,10^{-10}$ and $[-1.36,-1.31]\,10^{-10}$.
The same calculation bounds $B(c)>1/10$. Of 2,802 boxes visited
through depth nine, the tests discharge 595, 10, 64 and 1,433 leaves
in the order above. The other 700 boxes are internal nodes.

Here are the error bounds for reproducing the calculation.
Gaussian integrals use mesh $1/8$ from $-10$ to $10$ with full weights.
Enlarge each expectation and each partial derivative through order
two by $10^{-12}$ on either side before using the chain rule.
To check this allowance, on $|\Im z|\le1$ one has
$|\tanh(d(z+s))|\le2$, $|1-\tanh^2(d(z+s))|\le5$ for
$0\le d\le1.057$ and real $s$. With $|s|\le1.057$ and $|q|\le4$,
differentiating $R$ in $d,s,q$ or $M,H$ along $s=d$ gives integrands
bounded before multiplication by the normal density by
$10^5(1+(\Re z)^2)$. This follows using $(\tanh)'=1-\tanh^2$ and
$(1-\tanh^2)''=(6\tanh^2-2)(1-\tanh^2)$.
Each boundary integral is at most $4\cdot10^5$ in absolute norm.
Shifting the Fourier integral to these lines and summing the nonzero
frequencies in Poisson summation bounds the mesh error by
$8\cdot10^5/(e^{16\pi}-1)$. The discarded mesh tails are bounded by
$2\cdot10^5\int_{10}^\infty (1+x^2)e^{-x^2/2}\dd x/\sqrt{2\pi}$.
Both bounds are below $10^{-14}$.

Each basic binary64 operation rounds out by an adjacent representable
number. Machin's formula with 24 terms of each alternating arctangent
series bounds the normalising constant. For $-64\le x\le0$, evaluate
the Taylor polynomial of degree 18 at $x/128$, add
$[-3,3]\,10^{-23}$ and square seven times. Monotonicity then encloses
$\tanh$ by its endpoint values. Compile with IEEE round-to-nearest,
contraction disabled and no fast arithmetic. Repeating with mesh
$1/16$ gives 2,794 boxes and the same conclusion.

\subsection*{Computing the contact}
Restore $\eps$ by putting $G=\eps^2A^*A$. For $B>0$,
\eqref{eq:normal} shows that $u_*$ is the normalisation of
$(I+\lambda G)^{-1}\ell$ with
$\lambda=\rho(d)/(d B)$. Substitution gives a scalar equation for
$\lambda$. Conversely a solution gives the supporting normal and hence
the maximiser by concavity. In finite dimensions the remaining case
$B=0$ requires $\ell$ in the range of $G$. The direction is then
$G^\dagger\ell$, scaled to $d\rho(d)=1$ if this is feasible in the ball.
Components in the kernel do not change the pair. This procedure requires
no search over directions on a sphere.

\section{Which subspaces retain the minimax risk?}
For a closed subspace $V\subset\cH$ write $C_V$ for the minimax
risk using just $Y|_V$. A prior is least favourable if its Bayes
risk equals $C$. For $h\in V^\perp$ the fibre over $h$ consists of
the pairs with $P_{V^\perp}x=h$.

\begin{maintheorem}\label{index:maintheorem-800004}\label{th:fibre}
The following are equivalent.
\begin{enumerate}[label=(\roman*),itemsep=2pt]
\item $C_V=C$.
\item Some least favourable prior is carried by a single fibre.
\item On some nonempty fibre the minimax risk equals $C_V$.
\end{enumerate}
When these hold, disintegrating any least favourable prior by
$P_{V^\perp}x$ gives least favourable priors almost surely.
In particular the smallest number of linear measurements is the
minimum affine dimension of the signal support of a least favourable
prior, allowing infinity.
\end{maintheorem}

\begin{proof}\phantomsection\label{pr:fibre}
We first give the decision-theoretic details used in both directions.
Relative to zero noise mean, the likelihood at $x$ is
$L_x=\exp(\eps W(x)-\eps^2\norm x^2/2)$.
It varies weakly continuously in $L^2$ on bounded weakly topologised
sets of signals. Indeed one can first use the continuous Gaussian
shift integral against tests on finitely many coordinates, then
density and the uniform $L^2$ bound. Clipping rules to $[-T,T]$
therefore makes each risk continuous. Bayes risk is upper
semicontinuous in the prior as an infimum of continuous integrals,
so a maximising prior exists on the compact metrizable set $\cK$.

Its posterior mean $f_*$ is minimax. Indeed, adding mass $\theta$
at any point gives right derivative of Bayes risk equal to the
pointwise risk of $f_*$ minus its average. To see this, sandwich
the difference quotient by evaluating the old and new Bayes rules
on both priors. The new posterior converges pointwise almost surely
to the old one and both are bounded. The derivative is nonpositive,
as claimed. Quadratic loss and equivalence to the noise law give
uniqueness of the minimax rule up to null sets. The prior is carried
by the set of maximum risk. This reasoning applies also to the
projected problem.

If (ii) holds, observations in $V^\perp$ are independent noise with
a fixed mean under the prior. Its posterior uses only $V$, proving
(i). A prior as in (ii) now also gives (iii). Since the full risk
dominates the minimax risk on each fibre, (iii) implies (i).

Suppose (i) holds. For any least favourable prior $\pi$ the full
posterior equals a function $f(Y|_V)$. With $y=Y|_V$, form the finite
signed measure on $V^\perp$ obtained by pushing forward
\[
   (t-f(y)) L_{P_V x}(y)\dd\pi(x,t)
\]
by $P_{V^\perp}x$. Its Gaussian convolution is zero for almost every
$y$ by the posterior identity and Fubini's theorem. This implies
the signed measure vanishes. In fact test the convolution against
characteristic functions of finitely many coordinates at rational
frequencies, cancel the nonvanishing Gaussian factor and use
continuity and a countable orthonormal basis. Disintegrating now shows
that $f$ is also the posterior on almost every fibre. Its average loss
is $C$ and each conditional Bayes risk is at most $C$, so each equals
$C$ almost surely. Taking the closed span of signal differences on the
support proves the dimension assertion.
\end{proof}

\begin{lemma}\label{index:lemma-800003}\label{lm:centre}
On the unit ball a least favourable prior cannot be carried by a ball
of radius less than one, even with a different centre. If a least
favourable prior is carried by a fibre, the fibre is central.
\end{lemma}
\begin{proof}
We may work on the parameter ball, lifting a prior if necessary by
measurable selection from the weakly compact fibres. Translating the
support into a smaller concentric ball preserves Bayes risk because it
translates the observation and target by constants. A further small
translation $h$ with $\pair\ell h\ne0$ is still feasible. Uniqueness
gives $f_*(Y+\eps Ah)=f_*(Y)+\pair\ell h$ almost surely.
Gaussian equivalence allows iteration, contrary to boundedness.
For a noncentral fibre subtract the minimum norm solution $z$ of
$P_{V^\perp}Az=h$. The remaining parameters are orthogonal to $z$
and have norm at most $\sqrt{1-\norm z^2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:one}]\phantomsection\label{pr:one}
If $A\ell=0$, opposite target extremes are indistinguishable.
Otherwise the affine risk is strictly below $\norm\ell^2$, so an
optimal direction $e$ must satisfy $g=A^*e\ne0$.
If $e=A\ell/\norm{A\ell}$ is an eigenvector of $AA^*$, projection
of $u$ onto $L=\operatorname{span}\{\ell,g\}$ preserves both target and
score mean, and $AL\subset\R e$. Thus the central fibre alone realises
the projected experiment. Theorems~\ref{th:test} and \ref{th:fibre}
prove sufficiency.

Conversely let $e$ be optimal. There is a least favourable prior with
$Au\in\R e$ by Theorem~\ref{th:fibre} and Lemma~\ref{lm:centre}.
Suppose first that $\ell,g$ are independent. Every maximum of the
one-measurement risk lies in $L$ on its unit circle. Otherwise its
projection would be interior to the disk in $L$, where the target
can vary both ways with fixed score mean. This contradicts strict
convexity of squared risk in the target. If $L\cap A^{-1}(\R e)$
has dimension at most one, the prior therefore uses at most two points.
In the remaining case $A\ell$ and $AA^*e$ both lie in $\R e$, as required.

If $\ell,g$ are dependent, the projected experiment depends only on
$t$. The central prior must reach $|t|=\norm\ell$ in its support.
Otherwise its projected distribution could be realised on a smaller
ball by $u=t\ell/\norm\ell^2$, contradicting Lemma~\ref{lm:centre}
applied to the projected experiment, where this prior is least
favourable. A target extreme forces $u=\pm\ell/\norm\ell$, so
$A\ell\in\R e$ and $AA^*e=Ag\in\R e$.
\end{proof}

\begin{research}\label{index:research-800001}
For a Hilbert ball, is the smallest number of sufficient linear measurements
at a fixed strength determined by the spectral measure of $AA^*$ at $A\ell$
through a finite system of scalar moment inequalities for each proposed dimension?
\end{research}
\section{Exceptional strengths with a scalar observation}
For a set of positive strengths its logarithmic measure is the
Lebesgue measure of its logarithm. Here the target and the single
signal coordinate may vary independently subject to convex constraints.

\begin{maintheorem}\label{index:maintheorem-800005}\label{th:line}
For every compact convex $\cK\subset\R^2$ the strengths with $C>P$
have finite logarithmic measure near zero. Conversely, given any
set of finite outer logarithmic measure near zero, some compact
centrally symmetric convex $\cK\subset\R^2$ has $C>P$ at every
sufficiently small member of that set.
\end{maintheorem}

\begin{proof}\phantomsection\label{pr:line}
If the two extreme target faces have intersecting signal projections
then $C=P=T^2$. Otherwise orient the axis so that the closest half
difference at target height $T$ is $p_0>0$. Let $y=\log\eps$.
The maximising pair has $a(y)\to T$ and $p(y)\to p_0$ as $y\to-\infty$,
by comparison with $(p_0,T)$ and monotonicity of $M$.
On this tail $0<p\le p_0$ and $a=\omega(p)$.
The concave nondecreasing $\omega$ is Lipschitz here, using its
bound on an interval to the left. Comparing the two optimality
inequalities at two strengths shows that $p$ is nonincreasing in $y$,
since $\partial_y\psi(e^yp)=e^yp\rho(e^yp)$ is strictly increasing in
$p$. Uniqueness makes $p$ continuous.

For a bad $y$ take a violating point and choose $j$ so $j(t-t_0)\ge0$.
Set $h=j(x-x_j)$ and $\gamma=j(t_j-t)+bh$. The argument after
Lemma~\ref{lm:tangent} gives $h\ne0$ and
$0\le\gamma\le K\eps^6 h^2$ for a uniform constant $K>0$.
Replacing that endpoint yields the point
\[
       (p+h/2,\ a+(bh-\gamma)/2)\in D.
\]
If the supporting slope changes from $b$ to $b'$ in direction
$-\operatorname{sign}h$ by at least $4K\eps^6|h|$, comparison with
this new point forces every new maximiser of $a-b'p$ to move by
at least $|h|/4$. Indeed its gain over the old contact is at most
$|b-b'|$ times its displacement, and the displayed point gains
$(|b-b'||h|-\gamma)/2$.

Use the slope at $y-h$. At fixed $p$, the logarithm of
$\omega(p)e^y\rho(e^yp)$ has $y$ derivative at least one and is
uniformly Lipschitz in $p$ on the tail, since $\rho(d)\sim d$ and
$\rho'(d)\to1$. Thus either $|p(y-h)-p(y)|\ge\delta|h|$ for a fixed
small $\delta>0$, or the log slope changes in the required direction
by at least $|h|/2$. In the latter case $b\asymp\eps^2$ and boundedness
of $h$ give the preceding displacement estimate for all sufficiently
negative $y$. Intervals with endpoints $y,y-h$ therefore have variation
at least a fixed multiple of their length. The fivefold covering
lemma selects disjoint intervals whose fivefold enlargements cover the
bad set. Their total length is bounded by the total variation of $p$
divided by that multiple.

For the converse cover the logarithm of the prescribed tail by an
open set $O$ in a negative half-line of arbitrarily small total length.
Starting at $(p,a)=(1,1)$ at $-\infty$, solve
\[
 d=e^yp,\qquad g=d\rho'(d)/\rho(d),\qquad b=ae^y\rho(d),
 \qquad p'=-{\bf1}_O\,\frac{(1+g)p}{g+d\rho(d)},\qquad a'=bp'.
\]
Here primes on $p,a$ denote $y$ derivatives. The equations in integral
form have a unique solution near $(1,1)$ by contraction, because the
right sides are uniformly bounded and Lipschitz there times
$\mathbf{1}_O$, and $g$ extends smoothly to one at $d=0$.
Direct differentiation gives $(\log b)'=(1+g)(1-\mathbf{1}_O)$ almost
everywhere. Hence $b$ is nondecreasing and constant on every component
of $O$. Take the closed convex hull of this path and its negative.
At each $y$ the functional $a-b(y)p$ is maximised at the path point
with that parameter, by integration of $(b(z)-b(y))p'(z)$.
The negative path is strictly below it after restricting the tail.
This is the supporting inequality for the binary optimum by concavity.
Inside $O$ a nonconstant segment of contacts changes the reading, so
Lemma~\ref{lm:tangent} proves strict failure throughout $O$.
\end{proof}

\section{Finitely many transitions}
\begin{maintheorem}\label{index:maintheorem-800006}\label{th:tame}
For a compact convex semialgebraic $\cK\subset\R^m\times\R$ the set
$\{\eps>0:C=P\}$ is a finite union of intervals and points.
Near zero either $C=P$ identically or
$C-P\sim k\eps^\alpha$ with $k>0$ and $\alpha$ positive rational.
For $m=1$ equality always holds near zero.
\end{maintheorem}

The difficulty at zero is that the Gaussian averages in the test need
not be analytic in the variance. We give the needed definability
argument, including arbitrary bounded shifts. This also controls the
opposite limit in which the signal strength diverges.

\begin{lemma}\label{index:lemma-800004}\label{lm:heat}
On every compact rectangle $0\le z\le z_0$, $|w|\le w_0$, the functions
$\E\tanh^j(w+\sqrt z Z)$, $j=1,2$, are definable in the polynomially
bounded o-minimal structure of Rolin, Servi and Speissegger \cite{RSS}.
\end{lemma}
\begin{proof}
For positive variance the Gaussian density gives local analyticity.
Near zero take a small complex disk in $w$ about a fixed real value.
Using two independent normals in polar coordinates gives
\[
  G(z,w)=\frac1z\int_0^\infty e^{-t/z}\Phi(t,w)\dd t,\qquad
  \Phi(t,w)=\frac1{2\pi}\int_0^{2\pi}
    \tanh^j(w+\sqrt{2t}\cos\theta)\dd\theta.
\]
The average is analytic near $t=0$ by evenness in the square root.
It is bounded and holomorphic on a sector $|\arg t|<4\delta$ for
some $\delta>0$, uniformly on a smaller disk in $w$. Indeed for
bounded real part of the argument, the imaginary part can be kept
below $\pi/4$ in modulus by choosing the angle small. For large real
part the hyperbolic tangent is bounded. Rotating the ray of integration
therefore continues $G$ as a bounded holomorphic function to
$|\arg z|<\pi/2+2\delta$, decreasing $\delta$ if necessary.

Here are details connecting this continuation to the definition in
\cite[Sections 3.2 and 3.3]{RSS}. On the complementary sector
$|\arg(-z)|<\pi/2-\delta/2$ use instead the same integral from $0$
to $-r$, with $r>0$ inside the disk of analyticity of $\Phi$.
This gives a bounded holomorphic function there. Along each separating
ray $\arg z=\pm(\pi/2+\delta)$ its difference from $G$ is
$O(e^{-b/|z|})$ for some $b>0$. In fact use the ray
$\arg t=\pm3\delta$ for $G$, bound its tail beyond radius $r$ and
join the two truncated paths along the circle of radius $r$ on that
side. Along the joining arc $\Re(t/z)\ge r\sin\delta/|z|$.

Apply Cauchy's formula to the two sectors inside a fixed small circle
and add the results. The inner circles about zero disappear by
boundedness. On the principal sector this writes $G$ as a function
analytic on a disk plus Cauchy integrals of the jumps on the two rays.
Split each ray at radii $r_0/(k+1)$, $k=0,1,\ldots$, where $r_0$
is the outer radius. Each paired piece is holomorphic on the union
\[
 \{|\arg z|<\pi/2+\delta/2,\ |z|<R\}
 \ \cup\ \{|z|<R/(k+1)\}
\]
and is bounded there by $C e^{-b'k}$ for some $b'>0$, choosing
$R<r_0/4$. Indeed distance to the integration segment is bounded
below by a constant times its inner radius. The bounds are uniform
on the parameter disk. Shrinking both radii by half, Cauchy estimates
give the same geometric bound for the absolute Taylor coefficient
norm on the smaller polydisk. These are the defining summable bounds
with weight $(1,0)$ for variables $z$ and the centred shift, with
ordinary integer exponents. The paired pieces are real on the real
axis by conjugation. The Main Theorem of \cite{RSS}, applied on both
sides of the shift centre and using a finite cover, proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:tame}]\phantomsection\label{pr:tame}
A pair giving equality must have $d\le c$ by its midpoint, and
$|q|\le2$ everywhere by Jensen's inequality. Also $|w|=|ds|$ is
bounded by a universal constant. Otherwise reflect signs to have
$w\to+\infty$ and mix one tenth of the offending point with nine
tenths of the negative contact. The resulting $q$ is at most $-0.7$
and $w$ still tends to infinity, so the squared bias exceeds one,
uniformly for $d\le c$. Thus the existence of a pair whose posterior
risk is at most its pair risk everywhere is a definable condition,
by Lemma~\ref{lm:heat} with $z=d^2$. Such a pair is automatically
optimal. Identical signals at opposite target extremes are handled
separately. O-minimality gives the first conclusion, and
Theorem~\ref{th:line} gives the scalar case.

If strict failure holds near zero, choose a maximising pair definably
there. Indeed all $d,w$ are then bounded on pairs, and $a\to T$.
The excess $V$ in Theorem~\ref{th:test} is definable and positive.
Polynomial boundedness applied to $1/V(1/y)$ gives $V\ge\eps^N$
on a tail, increasing the integer $N$ if needed. Hence
$C-P\ge k_0\eps^{2N}$ with $k_0>0$.

For completeness, the minimax risk $C_n$ among polynomials of degree
at most $n$ is semialgebraic in $\eps$. Gaussian polynomial risks are
polynomials and the optimisation is a first-order formula over the
reals. Uniformly in the prior its posterior mean is approximated by
a polynomial in $Y$ of degree $n$ with squared error
$O(\eps^{2n+2})$. To see this Taylor expand the ratio of the two
likelihood integrals at zero strength. Differentiating posterior
expectations introduces centred factors $x\cdot Y-\eps\norm x^2$
and their derivatives. Induction bounds the derivative of order $j$
by $K_j(1+\norm Y)^j$, uniformly by boundedness of the parameters.
The Gaussian moments are uniformly finite. Projection and minimax
interchange for polynomial coefficients and priors now give
$0\le C_n-C=O(\eps^{2n+2})$. The interchange follows from compactness
of the prior space and convexity in the coefficients. Likewise Taylor
approximation of $M$ to even order $2n$ in \eqref{eq:mod} approximates
$P$ to that accuracy by a semialgebraic maximum over $D$.
Take $n>N$. Their difference has a nonzero leading Puiseux term by
the lower bound, and the error is of smaller order. Since $C,P\to T^2$
its exponent is positive.
\end{proof}

\begin{research}\label{index:research-800002}
For fixed $0<d<c$, how large can $\xi$ be in \eqref{eq:ellipse}
before the two-point prior ceases to be least favourable? The local
curvature condition $\beta(d)(\xi^2-d^2)\le M(d)B$ follows by
differentiating at the contact. Deciding which other points first
attain the risk would give a sharp threshold for each anisotropy.
\end{research}

\end{document}